\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.62in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage[hidelinks]{hyperref}
\makeatletter
\renewcommand{\@cite}[2]{\textup{[#1\if@tempswa, #2\fi]}}
\makeatother

\hypersetup{
  pdftitle={A Strict Upper Bound for the Growth Exponent of Three-Dimensional Loop-Erased Random Walk},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Loop-erased random walk, growth exponent, three-dimensional lattice, escape probability, discrete potential theory}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\sfP}{\mathsf{P}}
\newcommand{\sfE}{\mathsf{E}}
\newcommand{\mass}{\mathsf{mass}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cE}{\mathcal{E}}

\title{\vspace{-1.6em}\large\bfseries A Strict Upper Bound for the Growth Exponent\\[2pt]
of Three-Dimensional Loop-Erased Random Walk}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
Lawler's upper bound of five thirds for the growth exponent of three-dimensional loop-erased random walk is strict. For simple random walk from the center of an open Euclidean ball of radius $n$ in the cubic lattice, we bound the expected length of the loop erasure up to first exit by $C n^{5/3-\delta}$ for an explicit rational $\delta>0$. Optional stopping gives a boundary-weighted third moment without logarithmic loss. To save a power of $n$, we compare escape probabilities for thin and hittable crossings of an annulus with both exterior pieces fixed. We detect the resulting bias by counting marks in opposite orders of scale.
\end{abstract}

\section{Introduction}\label{sec:intro}

How much of a walk survives loop erasure? In the open Euclidean ball $D = B(0,n) \cap \Z^3$ of radius $n \ge 2$ about $0 \in \Z^3$, consider simple random walk $S = (S_k)_{k \ge 0}$ on $\Z^3$ with $S_0 = 0$. Let $T = \inf\{k \ge 0 : S_k \notin D\}$ be its first exit time from $D$ and $M_n$ the number of edges in the chronological loop erasure of $S[0,T]$. The upper growth exponent of loop-erased random walk (LERW) is
\[
  \overline{\beta}_3 := \limsup_{n \to \infty} \frac{\log \E M_n}{\log n}.
\]
Lawler's third-moment method gives $\E M_n \le C n^{5/3}$ (see Section~\ref{sec:literature}). A fixed improvement in the moment estimate changes only the constant. We save a power by applying the estimate on a small set of paths.

\begin{theorem}\label{thm:main}
Let $\delta > 0$ be the explicit positive rational constant specified in~\eqref{eq:params}. There exists an absolute constant $C < \infty$ such that
\[
  \E M_n \le C n^{5/3 - \delta} \qquad (n \ge 2).
\]
In particular, $\overline{\beta}_3 \le 5/3 - \delta$.
\end{theorem}

\begin{corollary}\label{cor:beta3}
Combined with Shiraishi's existence theorem~\cite[Theorem~1.1.4]{Shiraishi18}, the growth exponent $\beta_3$ of three-dimensional loop-erased random walk satisfies
\[
  \beta_3 \le \frac{5}{3} - \delta.
\]
\end{corollary}

Here $\beta_3$ is the limit corresponding to $\overline{\beta}_3$. Theorem~1.1.4 in the author's version (p.~3, (1.5)) is cited as Theorem~1.4 of~\cite{Shiraishi18}. Only the corollary uses existence of the limit, also stated on p.~687. Theorem~\ref{thm:main} is independent of it.

\subsection*{Escape from an erased prefix}
Let $q$ be the probability that a fresh walk from the tip of an erased prefix exits without hitting the prefix at positive times, and $\ell$ the sup distance from the tip to the complement. Under the reversed-prefix law $\sfP$ of Section~\ref{sec:moments}, counting surviving vertices gives $\E M_n=Z\sfE q$ with $Z\asymp n^2$. H\"older's inequality on the whole space gives only Lawler's exponent.

It suffices instead to find an event $\cE$ such that $\cE\cup\{q<n^{-1}\}$ carries a fixed fraction of $\sfE q$, while $\sfE[\ell^{-1}1_{\cE}]\le C n^{-1-a}$ for some $a>0$. Indeed, H\"older's inequality on this exceptional event gives
\[
  \E M_n \le C n^2\left(n^{-1}+(\sfE[\ell^2 q^3])^{1/3}
                   (\sfE[\ell^{-1}1_{\cE}])^{2/3}\right)
  \le C' (n+n^{5/3-2a/3}),
\]
since the proof of Proposition~\ref{prop:third-moment} gives $\sfE[\ell^2 q^3]\le 27n$.

To specify $\delta$, we first fix the cost of following a tube and the gap in escape probabilities. These determine the separation of the annuli and then the width of a thin crossing. Powers and ceilings are exact; logarithms are natural.
\begin{equation}\label{eq:params}
\begin{aligned}
  c &= 10^{20}, \qquad H = c^{10}, \qquad B = H^{15}, \\
  t(v) &= H^{-\lceil 10^8 HB / v \rceil} \quad (0 < v \le 1), \qquad t_0 = t(10^{-6}), \\
  d &= t_0^{20}, \qquad g = t_0^3, \qquad f = g/4, \qquad \sigma = df/1000, \\
  J &= H^{20}\sigma^{-2}, \qquad L = (HJ)^{10}, \qquad K = L^{\lceil 100/\sigma \rceil}, \\
  w &= 2^{-\lceil H^{10} B K^2 / d \rceil}, \qquad r_* = 10^6 H^2 / w, \qquad p = t(w)^3, \\
  \rho &= \sigma^2 p^2 / 100, \qquad \delta = \frac{\rho}{100 L}.
\end{aligned}
\end{equation}
Both $L$ and $r_*$ are integers divisible by $1000$. The parameters in~\eqref{eq:params} depend only on earlier entries. The rational $\delta$ is very small; we give neither the exact value of $\beta_3$ nor a new lower bound.

\subsection*{How escape biases the crossing of an annulus}

In the third-moment argument (Section~\ref{sec:moments}), the first vertex of the erased exit path visited by a second walk identifies the mark. Summing over the free length of one leg of the second walk gives a mean stopping time. Optional stopping supplies the factor $\ell^2$ without a logarithmic loss.

Why should paths contributing much to the first moment be atypical? In an annulus about the tip we vary the middle of the erased path while fixing both exterior pieces (Sections~\ref{sec:resampling} and~\ref{sec:contrast}). On a good active exterior the escape probability for any hittable middle in $\cL$ is at most $1-d$ times that for any thin middle in $\cH$. Both classes have conditional mass at least $p$, even when the walk can barely escape the obstacles near the endpoints. Cutting at the first shell hit from each end makes both survival factors cancel against the normalizing sum.

To detect this bias on many scales (Sections~\ref{sec:locality} through~\ref{sec:two-orders}), we mark a fraction of each class so that the marks have nearly equal conditional probabilities. A determinant bound uniform in the length of the middle makes local marking possible. Ordered tube crossings of the raw walk yield many active annuli even after we account for later returns. A few bad exteriors could still contain all the rare marks. But resampling one middle preserves the inner obstruction at smaller scales and the outer one at larger scales. We can thus estimate the two counts in opposite orders without assuming independence.

A signed count distinguishes the original law from its weighting by escape. In Section~\ref{sec:finish} we show that $\sfE[qW]\le0$, where $W$ counts marked hittable crossings on good exteriors and subtracts the corresponding count of thin crossings at a slight discount. Under the original law, outside $\cE\cup\{q<n^{-1}\}$, concentration and telescoping give $W\ge\sigma pm$ on $m$ scales. Since $W\ge-m$ everywhere, the exceptional or small-escape paths carry the required fraction of the escape weight.

\begin{remark}\label{rem:jensen}
Strictness in Jensen's inequality alone does not imply a power saving. For example, if $q_n = n^{-1/3} V$ with $V \in \{1/2, 1\}$ equiprobably, then $\E q_n^3 = 9/(16n)$ while $(\E q_n)^3 = 27/(64n)$. The ratio is $4/3$ for every radius. In our argument a linear advantage across $\Theta(\log n)$ scales, with failure probability exponentially small in the number of scales, suffices for a power saving.
\end{remark}

Theorem~\ref{thm:main} uses only the estimates proved in Sections~\ref{sec:moments} through~\ref{sec:finish}. Section~\ref{sec:literature} places the argument in context and describes the finite checks in \texttt{verify.py}.

\section{Erased prefixes and the third moment}\label{sec:moments}

Reversal of a walk need not commute with loop erasure. To read the erased prefix backwards from a marked vertex, we need only reversal in law.

Distances to complements are lattice-site distances. We write $e_1 = (1,0,0)$ for the first coordinate vector. For a path $X$, the set $X[i,j]$ in an intersection consists of the sites visited at integer times $i \le k \le j$ (none if $j < i$). First hits include time zero unless stated otherwise. The strong Markov property follows by conditioning on each finite stopping time value and history, after which the increments retain their independent simple random walk law. Summing these nonnegative probabilities covers finite hits at unbounded times as well.

Simple random walk on $\Z^3$ moves to each neighbor with probability $1/6$. For finite $U \subset \Z^3$, let $P_U$ be the transition matrix restricted to $U$ and $G_U = \sum_{j \ge 0} P_U^j = (I - P_U)^{-1}$ the killed Green matrix. A straight run of $\operatorname{diam}(U) + 1$ steps in the $+e_1$ direction leaves $U$ from any starting point. Thus the exit time has a geometric tail on blocks of fixed length, giving $\rho(P_U) < 1$ and $(I-P_U)^{-1} = \sum_{j \ge 0} P_U^j$. With each walk of $k$ steps weighted by $6^{-k}$, the entry $G_U(z,y)$ counts all walks in $U$ from $z$ to $y$, including those with earlier visits to $y$.

We write $V(\eta)$ for the vertex set of a path $\eta$ and $|\eta|$ for its number of edges.

\begin{lemma}[Determinant identity and reversal in measure]\label{lem:det}
For any finite set $U \subset \Z^3$ and any simple path $\eta$ in $U$, the total weight of all walks in $U$ sharing the endpoints of $\eta$ whose chronological loop erasure is $\eta$ equals
\begin{equation}\label{eq:det}
  6^{-|\eta|} F_U(V(\eta)), \qquad
  F_U(A) := \frac{\det(I - P_{U \setminus A})}{\det(I - P_U)},
\end{equation}
with the empty determinant taken to be $1$. In particular, reversing $\eta$ preserves its total erased-path weight, and for disjoint subsets $A, A' \subset U$ one has the factorization
\[
  F_U(A \cup A') = F_U(A) F_{U \setminus A}(A').
\]
\end{lemma}

\begin{proof}
For $\eta = (v_0, v_1, \dots, v_k)$ let $U_j = U \setminus \{v_0, \dots, v_{j-1}\}$ for $0 \le j \le k+1$, so $U_{k+1}=U\setminus V(\eta)$. Each return to $v_0$ resets the stack to $(v_0)$. Thus erasure retains $v_0$ and, if present, the step after its last visit, then proceeds on the suffix. A walk in $U$ from $v_0$ to $v_k$ erases to $\eta$ precisely when it decomposes uniquely into a loop at $v_0$ in $U_0$, the edge $(v_0,v_1)$, a loop at $v_1$ in $U_1$, and so on, ending with a loop at $v_k$ in $U_k$. Loops may have length zero. The total weight is
\[
  6^{-k} \prod_{j=0}^{k} G_{U_j}(v_j, v_j).
\]
By Cramer's rule applied to $(I - P_{U_j})^{-1}$, each diagonal Green entry satisfies $G_{U_j}(v_j, v_j) = \det(I - P_{U_{j+1}}) / \det(I - P_{U_j})$. Multiplying over $j = 0, \dots, k$ telescopes to~\eqref{eq:det}, including the terminal loop at $v_k$. Reversal of $\eta$ preserves both $|\eta|$ and $V(\eta)$, hence preserves the total weight~\eqref{eq:det}. The disjoint factorization is immediate from the ratio definition of $F_U$.
\end{proof}

Returning to $D = B(0,n) \cap \Z^3$, we write
\[
  Z := \sum_{x \in D} G_D(0,x) = \E T.
\]
For every $k \ge 0$, summing conditional increments of $|S_j|_2^2$ before exit (each having conditional expectation $1$) yields $\E |S_{k \wedge T}|_2^2 = \E(k \wedge T)$. Letting $k \to \infty$ by bounded convergence on the left and monotone convergence (with the geometric exit tail) on the right gives
\[
  n^2 \le Z \le (n+1)^2.
\]
By symmetry of $G_D$, $Z = \sum_{x \in D} G_D(x,0)$. This gives a probability law $\sfP$ on simple paths $\eta$ in $D$: each raw walk in $D$ from any $x \in D$ to $0$ contributes weight $6^{-\text{length}}/Z$ to its chronological loop erasure $\eta$, oriented from $x$ to $0$. The endpoint need not be the first visit to the origin. For a fresh simple random walk $X$ from $x$ with exit time $T_X = \inf\{k \ge 0 : X_k \notin D\}$, let
\[
  q(\eta) := \Prob^x\{X[1, T_X) \cap V(\eta) = \varnothing\}, \qquad \mu := \sfE q,
\]
where a positive-time return to $x$ counts as a hit. We also need the total mass of avoiding legs of arbitrary length,
\[
  U(\eta) := \sum_{k \ge 0} \Prob^x\{k < T_X,\; X[1,k] \cap V(\eta) = \varnothing\},
\]
which is finite by the geometric exit tail. Let $\ell = \ell(x) := \dist_\infty(x, D^c)$.

\begin{proposition}[First moment and boundary-weighted third moment]\label{prop:third-moment}
With the definitions above,
\begin{equation}\label{eq:third-moment}
  Z \mu = \E M_n, \qquad Z \, \sfE[q^2 U] \le |D|.
\end{equation}
Moreover, there is an absolute constant $C < \infty$ such that for every $n \ge 2$,
\begin{equation*}
  \sfE[\ell^2 q^3] \le C n \log n. \tag{3a}\label{eq:weighted-third}
\end{equation*}
\end{proposition}

\begin{proof}
For the identity in~\eqref{eq:third-moment}, each exit walk $S[0,T]$ from $0$ admits one mark per interior vertex $x \in D$ of its erasure, hence $M_n$ marks since the last edge leaves $D$. Splitting $S[0,T]$ at the last visit to $x$ gives a prefix $\gamma$ in $D$ from $0$ to $x$ and a continuation $\alpha$ from $x$ to exit avoiding $V(\operatorname{LE}(\gamma))$ at positive times. Such pairs $(\gamma,\alpha)$ correspond bijectively to walks with a mark on $\operatorname{LE}(\gamma \oplus \alpha)$. At the last visit to $x$, the vertex $x$ tops the stack. Avoiding $V(\operatorname{LE}(\gamma))$ preserves $x$, whereas a visit to an earlier stack vertex erases $x$ permanently. Summing over $x \in D$, erased prefixes $P$ from $0$ to $x$ and continuations $\alpha$, we may reverse $P$ by Lemma~\ref{lem:det} since avoidance depends only on $V(P)$ and $x$. Thus $\E M_n = Z \mu$.

To obtain the inequality in~\eqref{eq:third-moment}, we augment the split $(\gamma, \alpha)$ at $x$ with two additional paths started from $x$: a walk $\lambda = (x = \lambda_0, \dots, \lambda_k = y)$ in $D$ of arbitrary length $k \ge 0$ avoiding $P = V(\operatorname{LE}(\gamma))$ at positive times, and an exit walk $\omega$ from $x$ avoiding $P$ at positive times. These paths determine two exit walks
\[
  S = \gamma \oplus \alpha, \qquad W = \lambda^{\leftarrow} \oplus \omega,
\]
where $\lambda^{\leftarrow}$ reverses $\lambda$, so $S$ starts at $0$ and $W$ at $y \in D$. Since $\alpha$ avoids $P$ at positive times, $\operatorname{LE}(\gamma)$ is an initial segment of $\operatorname{LE}(S)$. Neither $\lambda$ nor $\omega$ visits $P$ at positive times. Thus $W$ misses all vertices of $\operatorname{LE}(\gamma)$ preceding $x$, and $x$ occurs in $W$ only at time $k$ (also for $k=0$, when $W$ starts at $x$).

The pair $(S,W)$ now determines $x$: it is the first vertex along $\operatorname{LE}(S)$ from $0$ that belongs to $V(W)$. We recover $\gamma$ and $\alpha$ by splitting $S$ at its last visit to $x$, and $k$, $\lambda$ and $\omega$ by splitting $W$ at its unique visit to $x$ and reversing the initial segment.
This injection preserves weights: $6^{-|\gamma|-|\alpha|-k-|\omega|} = 6^{-|S|-|W|}$. All exit walks $S$ from $0$ paired with exit walks $W$ from arbitrary $y \in D$ have total mass $\sum_{y \in D} 1 \cdot 1 = |D|$. Summing instead over $x$, $\gamma$, $\alpha$, $\lambda$ and $\omega$ and reversing the erased prefix by Lemma~\ref{lem:det} gives $Z \sfE[q^2 U]$. Nonnegativity justifies the rearrangement and proves~\eqref{eq:third-moment}.

So far we have only two escape factors. The third comes from the leg whose length was free: its total mass counts the time available to move away from the starting point. For fixed $\eta$ let
\[
  \tau=T_X\wedge\inf\{j\ge1:X_j\in V(\eta)\}.
\]
The $k$th summand of $U$ is $\Prob^x(\tau>k)$, so $U=\E^x\tau$. Optional stopping for $|X_j-x|_2^2-j$ at $\tau\wedge k$ gives the identity below as $k\to\infty$: the displacement is bounded by $2n+1$, and $\tau\wedge k$ increases to $\tau\le T_X$. On escape, an event of probability $q$, the displacement is at least $\ell$. Hence
\[
  \ell^2 q \le \E^x|X_\tau-x|_2^2=U,\qquad
  \sfE[\ell^2 q^3]\le \sfE[q^2U]\le |D|/Z\le 27n.
\]
In particular, this proves~\eqref{eq:weighted-third} without the logarithmic loss, since $\log n\ge\log 2$.
\end{proof}

\section{Green functions and crossings of tubes}\label{sec:walk}

A crossing estimate must serve two purposes: to follow a route up to a stopping time and to join two prescribed endpoints. Both estimates follow from occupation bounds.

We use $\|\cdot\| = \|\cdot\|_\infty$ on $\Z^3$, writing $C_s(z) = \{y \in \Z^3 : \|y-z\| \le s\}$ and $\partial C_s(z) = \{y \in \Z^3 : \|y-z\| = s\}$ for integer $s \ge 0$. For real $a\ge0$ we put $C_a=C_{\lfloor a\rfloor}$, also for translated cubes. An omitted center is the local origin (usually $x$). We write $G$ for the Green function of simple random walk on all of $\Z^3$.

\subsection{Green function and occupation estimates}\label{sec:green}

\begin{lemma}\label{lem:green}
Let $c$ and $H$ be as in~\eqref{eq:params}.
\begin{enumerate}
\item For all $y, z \in \Z^3$ with $a = \|y-z\|$,
\begin{equation}\label{eq:green}
  \frac{1}{c(1+a)} \le G(y,z) \le \frac{c}{1+a}.
\end{equation}
\item If $s \ge 1$ is an integer, $\|y-z\| \le 10s$, and $z$ lies at sup distance at least $Hs$ from $U^c$, then
\begin{equation}\label{eq:killed-green}
  \sum_{k=0}^{Hs^2} P_U^k(y,z) \ge \frac{c^{-2}}{s},
\end{equation}
where killed walks are counted strictly prior to exit from $U$.
\item For every integer $R \ge 1$,
\begin{equation}\label{eq:cube-hit}
  \sup_{y \in \Z^3} \sum_{z \in C_R} G(y,z) \le c^2 R^2, \qquad
  \Prob^y\{\text{hit } C_R\} \le \frac{c^3 R}{\|y\|} \quad (\|y\| \ge 2R),
\end{equation}
and moreover $\sum_{z \in C_R} (1 + \|y-z\|)^{-2} \le 1000 R$ for every $y \in C_R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p_k$ be the $k$-step transition kernel of simple random walk on $\Z^3$. Its lazy counterpart (holding with probability $1/2$) has Fourier multiplier
\[
  \psi(\theta) = \frac{1}{2} + \frac{1}{6}\sum_{j=1}^3 \cos \theta_j, \qquad \theta \in [-\pi,\pi]^3.
\]
Here Fourier inversion amounts to termwise integration of the finite trigonometric expansion on $[-\pi,\pi]^3$ with normalized Lebesgue measure. By concavity of $\sin$ on $[0,\pi/2]$ and $|\sin v| \le |v|$, we have $2u^2/\pi^2 \le 1 - \cos u \le u^2/2$ for $|u| \le \pi$. Since $1/(3\pi^2) > 1/30$, it follows on $[-\pi,\pi]^3$ that
\[
  0 \le \psi(\theta) \le e^{-|\theta|_2^2/30}, \qquad \psi(\theta) \ge 1 - \frac{|\theta|_2^2}{12}.
\]
The $k$th power of the nonlazy multiplier $\phi(\theta) = \frac{1}{3}\sum_{j=1}^3 \cos\theta_j$ satisfies $|\phi(\theta)|^k \le \psi(\theta)^k + \psi(\theta + (\pi,\pi,\pi))^k$, because $\phi(\theta + (\pi,\pi,\pi)) = -\phi(\theta)$. Integrating the Gaussian bound gives $\sup_z p_k(z) \le 10^3 k^{-3/2}$ for every $k \ge 1$.

For a single coordinate of simple random walk, the per-step moment generating function is $\frac{2}{3} + \frac{1}{3}\cosh u \le \cosh u \le e^{u^2/2}$ by Taylor series comparison. Optimizing $u$ and taking a union bound over the six signed coordinates gives $\Prob(\|S_k\| \ge b) \le 6 e^{-b^2/(2k)}$. For $k \ge 2$ and $a = \|z-y\|$, splitting a $k$-step walk at $\lfloor k/2 \rfloor$ forces at least one half to have sup displacement at least $a/2$; bounding that half by $6 e^{-a^2/(8k)}$ and the other half by its supremum gives $p_k(z-y) \le 10^5 k^{-3/2} e^{-a^2/(8k)}$. For $a \ge 1$, summing over $k \le a^2$ via $e^{-a^2/(8k)} \le 8k/a^2$ and over $k > a^2$ via the $k^{-3/2}$ tail (together with $k=0,1$ and $a=0$) establishes the upper bound in~\eqref{eq:green}.

For the lower bound in~\eqref{eq:green}, set $m = 10^6(1+a)^2$ and consider $m \le k \le 2m$. On the ball $|\theta|_2 \le 100/\sqrt{k}$, the phase satisfies $|\theta \cdot (z-y)| \le 100\sqrt{3}\, a / \sqrt{k} < 0.174$, so $\cos(\theta \cdot (z-y)) \ge 1/2$. On the inner cube $\|\theta\| \le 1/\sqrt{k}$, Bernoulli's inequality yields $\psi(\theta)^k \ge 1 - k \cdot 3/(12k) = 3/4$. Outside $|\theta|_2 \le 100/\sqrt{k}$, splitting the Gaussian factor in half bounds the absolute integral by $e^{-10000/60}(60\pi)^{3/2} k^{-3/2}$. Hence the lazy kernel satisfies $p_k^{\mathrm{lazy}}(z-y) \ge 10^{-4} k^{-3/2}$ for all $m \le k \le 2m$. Since the lazy Green function equals $2G$ (the mean time spent at each site before the next move, counting arrival, is $2$), summing over $k \in [m, 2m]$ gives $G(y,z) \ge \frac{1}{2} m \cdot 10^{-4}(2m)^{-3/2} \ge c^{-1}(1+a)^{-1}$, proving~\eqref{eq:green}.

For~\eqref{eq:killed-green}, the lower bound in~\eqref{eq:green} applies with $1 + \|y-z\| \le 11s$. Two terms are lost. By the strong Markov property on leaving $U$, subsequent visits to $z$ contribute at most $\sup_{w \notin U} G(w,z) \le c/(Hs)$, and times $k > Hs^2$ contribute at most $\sum_{k > Hs^2} 10^3 k^{-3/2} \le 2000 / (\sqrt{H} s)$. Thus the truncated sum is at least $(1/(11c) - c/H - 2000/\sqrt{H}) s^{-1} \ge c^{-2}/s$.

Finally, each sup-norm shell of radius $j \ge 1$ contains $24j^2 + 2$ vertices. Summing~\eqref{eq:green} over shells around $y$ up to radius $3R$ when $\|y\| \le 2R$, and bounding $G(y,z) \le c/R$ otherwise, gives the first estimate in~\eqref{eq:cube-hit} as well as $\sum_{z \in C_R}(1+\|y-z\|)^{-2} \le 1000 R$ for $y \in C_R$. For $\|y\| \ge 2R$, the expected number of visits to $C_R$ from $y$ is at most $|C_R| \cdot 2c/\|y\| \le 54c R^3 / \|y\|$, whereas from any first hit of $C_R$ the expected number of visits to $C_R$ is at least $|C_R| \cdot (c(2R+1))^{-1} \ge R^2/c$ by~\eqref{eq:green}; taking the ratio proves the second estimate in~\eqref{eq:cube-hit}.
\end{proof}

\subsection{Harmonic estimates and tube transitions}\label{sec:harmonic}

\begin{lemma}[Harmonic mean-value, Harnack, and tube estimates]\label{lem:harmonic}
Let $c$, $H$, $B$, and $t(\cdot)$ be as in~\eqref{eq:params}.
\begin{enumerate}
\item If $h \ge 0$ is harmonic in the interior of $C_{3s}(z)$ for an integer $s \ge 4$, then
\begin{equation}\label{eq:mean-val}
  h(z) \le c^2 s^{-3} \sum_{y \in C_{2s}(z)} h(y).
\end{equation}
\item If $h \ge 0$ is harmonic throughout $C_{3Hs}(z)$ for an integer $s \ge 1$, then
\begin{equation}\label{eq:harnack}
  \min_{C_s(z)} h \ge H^{-3} \max_{C_s(z)} h.
\end{equation}
\item Let $0 < v \le 1$ and let $r \ge 10^6 H^2 / v$. Consider a polygonal route of at most $20$ segments with lattice endpoints and total sup-norm length at most $100 B r$. Then:
  \begin{enumerate}
  \item A simple random walk started from the initial endpoint stays within sup distance $vr$ of the route and reaches a point within sup distance $vr/10$ of the far endpoint, progressing monotonically along the subdivision centers defined in the proof, with probability at least $t(v)$ (at a stopping time after which its continuation is free).
  \item The total weight of walks staying within sup distance $vr$ of the route and ending at the exact specified far endpoint is at least $t(v)/r$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{eq:mean-val}, we average the exit distributions from concentric cubes. For $j \in \{s, \dots, 2s\}$, let $\tau_j$ be the first hit of $\partial C_j(z)$. Iterating the harmonic averaging identity and letting the geometric exit tail vanish gives $h(z) = \sum_{y \in \partial C_j(z)} \Prob^z(S_{\tau_j} = y) h(y)$. For any boundary point $y \in \partial C_j(z)$ and any interior neighbor $w$ of $y$ in $C_{j-1}(z)$, at least one coordinate of $w-z$ lies at distance $1$ from $\pm j$. By symmetry of the killed Green function in $C_{j-1}(z)$, the exit atom satisfies $\Prob^z(S_{\tau_j} = y) = \frac{1}{6} \sum_{w \sim y, \, w \in C_{j-1}(z)} G_{C_{j-1}(z)}(w, z)$. From $w$, reaching $z$ before leaving $C_{j-1}(z)$ requires that coordinate to reach level $\lfloor j/2 \rfloor$ (measured in that face's direction) before hitting $j$, which has probability at most $2/j$ by the linear gambler's ruin martingale (stopped at the two levels, using bounded convergence and the exit tail). Upon reaching level $\lfloor j/2 \rfloor$,~\eqref{eq:green} bounds the Green function to $z$ by $3c/j$. Summing over the at most $6$ neighbors $w$ with step weights $1/6$ gives $\Prob^z(S_{\tau_j} = y) \le 6c/j^2$. Averaging over $j = s, \dots, 2s$ (noting $s \ge 4$) yields~\eqref{eq:mean-val}.

For~\eqref{eq:harnack}, when $s \ge 4$,~\eqref{eq:mean-val} bounds $\max_{C_s(z)} h$ by $c^2 s^{-3} \sum_{C_{3s}(z)} h$. For $1 \le s \le 3$ the bound follows from $c^2 s^{-3} \ge 1$. For any $y \in C_s(z)$, stopping the walk at exit from $C_{2Hs}(z)$ preserves the harmonic expectation; summing over times $0 \le k \le Hs^2$ and dropping exited paths gives $(Hs^2+1) h(y) \ge \sum_{w \in C_{3s}(z)} \sum_{k=0}^{Hs^2} P_{C_{2Hs}(z)}^k(y,w) h(w) \ge c^{-2} s^{-1} \sum_{C_{3s}(z)} h$ by~\eqref{eq:killed-green}. Dividing by $Hs^2 + 1$ and using $2Hc^4 \le H^3$ yields~\eqref{eq:harnack}.

The tube estimates depend on the order in which the walk visits a chain of cubes. With $l = \lfloor vr / (100H) \rfloor \ge 10^4 H$, we divide each segment into pieces of sup-norm length at most $l$, rounding each subdivision point coordinatewise to the nearest lattice site; let $w_0, w_1, \dots, w_N$ be the resulting sequence of centers (with $N \le 10^6 HB/v$, including one final step even for a constant route). We stop successively on first hitting the cubes $C_l(w_i)$, allowing time zero at each transition. The order refers to these stopping times, not to monotonicity of the walk itself.

From any point of $C_l(w_{i-1})$, every point of $C_l(w_i)$ lies within sup distance $5l$. For the walk killed upon leaving $C_{3Hl}(w_i)$, equations~\eqref{eq:killed-green} and~\eqref{eq:cube-hit} give expected occupation of $C_l(w_i)$ at least $(2l+1)^3 c^{-2}/l$ and maximum expected occupation from any first hit at most $c^2 l^2$, so the hitting probability is at least $c^{-4} \ge H^{-1}$ while staying within $3Hl + l < vr$ of the subsegment. Multiplying over the $N$ transitions proves~(a), with final position inside $C_l(w_N) \subset C_{vr/10}(w_N)$. For~(b), instead of stopping on entry into the final cube we sum over walks ending at its center. We use the Green mass bound~\eqref{eq:killed-green} to the exact terminal site $w_N$, contributing at least $c^{-2}/l \ge c^{-2}/r$; the successive first-hit stopping rules determine all intermediate cut times uniquely from the resulting walk, so there is no overcounting, and $c^{-4(N-1)} c^{-2}/r \ge t(v)/r$.
\end{proof}

\section{Resampling a crossing with the exterior fixed}\label{sec:resampling}

For resampling to preserve both exterior pieces, the cuts must be recoverable after the crossing changes. With $x \in D$ fixed and $x$ as local origin, for integer $r \ge r_*$ divisible by $1000$ we put
\[
  b := B r, \qquad R := H^{10} r, \qquad s := 10 R, \qquad z := 5 R e_1.
\]
We assume that $C_{2Jb} \subset D$ and that the terminal vertex of $\eta$ (the original origin $0$) lies outside $C_{2Jb}$. On the simple path $\eta$ (which starts at the local origin $x$ and ends outside $C_{2Jb}$), let $u$ be the first vertex at sup radius $r$, and let $v$ be the last vertex at sup radius $b$. Denote by $P$ the prefix of $\eta$ through $u$, by $F$ the suffix of $\eta$ starting at $v$, and by $A$ the middle segment from $u$ to $v$ (including both endpoints). When convenient we identify paths with their vertex sets. By construction, $P \setminus \{u\} \subset C_{r-1}$ and $F \setminus \{v\} \subset C_b^c$.

We call the scale \emph{active} if
\begin{equation}\label{eq:active}
\begin{split}
  &u_1 = r, \qquad |u_2|, |u_3| \le \frac{r}{10}, \qquad
   v_1 = b, \qquad |v_2|, |v_3| \le \frac{b}{10}, \\
  &A \subset \{y \in \Z^3 : r/2 \le \|y\| \le 2b\} =: \cR,
\end{split}
\end{equation}
where all coordinates are relative to $x$.

\begin{lemma}[Exact conditional distribution of erased middles]\label{lem:cond-law}
Condition on $x$, $P$, $F$, and the event that the scale is active. Put $E := (P \setminus \{u\}) \cup (F \setminus \{v\})$. The admissible middles $A$ are precisely the simple paths in $\cR$ from $u$ to $v$ disjoint from $E$, and their conditional probabilities under $\sfP$ are proportional to
\begin{equation}\label{eq:cond-law}
  6^{-|A|} F_{D \setminus E}(A).
\end{equation}
\end{lemma}

\begin{proof}
Since $P \setminus \{u\}$ lies strictly inside $C_r$ and $F \setminus \{v\}$ strictly outside $C_b$, joining $P$, any simple $A \subset \cR$ from $u$ to $v$ avoiding $E$, and $F$ gives a simple path $\eta' = P \oplus A \oplus F$ in $D$. The first hit of radius $r$ remains $u$ and the last hit of radius $b$ remains $v$. Apart from confinement to $\cR$, no further passage restriction falls on $A$. Since $E \cap A = \varnothing$, Lemma~\ref{lem:det} gives
\[
  6^{-|\eta'|} F_D(E \cup A) = 6^{-|P|-|F|} F_D(E) \cdot 6^{-|A|} F_{D \setminus E}(A).
\]
The first factor depends only on the exterior $(P,F)$, so normalizing over admissible $A$ yields~\eqref{eq:cond-law}.
\end{proof}

Later we will need to recognize the two kinds of crossing without knowing the distant exterior. We therefore allow an arbitrary subset of $E$ outside the local window $\{y : r/J \le \|y\| \le Jb\}$ to be deleted from the forbidden set; write $E'$ for the remaining forbidden set and $U := D \setminus E'$ for the resulting domain in~\eqref{eq:cond-law}. This changes only the weights, not the list of admissible middles $A \subset \cR \setminus E$.

The distinction between the two classes of admissible middles $A$ is geometric:
\begin{itemize}
\item The \emph{high-escape} (thin) event $\cH$ requires every vertex of $A$ to lie within sup distance $30wr$ of the polygonal line
\[
  u, \qquad u + \tfrac{r}{2} e_1, \qquad v - \tfrac{r}{2} e_1, \qquad v.
\]
\item The \emph{low-escape} (hittable) event $\cL$ is defined by a test walk. An independent simple random walk $Y$ starts uniformly on $C_r(z)$ and runs up to but not including its first hit of $\partial C_{10r}(z)$. If $a(A)$ is the probability that it visits $A$ during this time, the event requires $a(A) \ge t_0^{15}$.
\end{itemize}

\subsection{The two shell cuts and thin crossings}\label{sec:thin}

\begin{lemma}\label{lem:thin}
For every active exterior and every truncation $E'$ as above, the conditional probability of $\cH$ under the weight~\eqref{eq:cond-law} on $U = D \setminus E'$ is at least $p$.
\end{lemma}

\begin{proof}
For either shell radius $h \in \{\lceil 10wr \rceil, r/1000\}$, the cube $C_h(u)$ about $u$ has forward face $\{y \in \partial C_h(u) : y_1 = u_1 + h\}$ in the free slab $\{r < y_1 < b\}$. The cube $C_h(v)$ about $v$ has inward face $\{y \in \partial C_h(v) : y_1 = v_1 - h\}$. By~\eqref{eq:active}, sites of $E'$ in $C_h(u)$ satisfy $y_1 < u_1$, and sites of $E'$ in $C_h(v)$ satisfy $y_1 > v_1$. From each endpoint we stop at the first hit of its shell $\partial C_h$. The probabilities $l_u,l_v$ of avoiding $E'$ up to and including that hit are positive by straight runs into the slab. We read each leg from its endpoint, the second backwards.

Survival with first hit on the forward face has probability at least $l_u/6$, and likewise at least $l_v/6$ on the inward face. Indeed, from $u$ the six faces are equiprobable for unrestricted walk: a first hit cannot lie on two faces. From a site of $C_h(u)$ with $y_1\le u_1$, the probability of first hitting the forward face is at most $1/6$. Identical increments give monotonicity in the first coordinate. Moving a transverse coordinate away from the center can only decrease this probability. To see this we translate $u$ to $0$ and compare two starts with $0\le |y_2|<|y'_2|$ and equal coordinates $1$ and $3$. Until their absolute second coordinates meet, we couple the walks by giving equal probability to four moves: a common step in coordinate $1$ or $3$, or a step in coordinate $2$ for just the first or just the second walk. The sign is fair, and we take absolute values in coordinate $2$. Each marginal is the reflected coordinate image of a walk with holding probability $1/4$; holds do not affect the first shell hit. The ordered levels cannot cross without meeting, after which we move them identically. Thus a forward hit by the farther walk forces one by the nearer walk. Stopping at the first hit of $E'\cup\partial C_h(u)$ loses at most $(1-l_u)/6$ of the unrestricted forward mass: every obstacle encountered is in the opposite half, including any obstacle on the shell itself. Reflection gives the claim at $v$.

By Lemma~\ref{lem:det}, the normalizing sum is at most $G_U(u,v)$. Each such walk has two cuts: the first hit of $\partial C_h(u)$ from $u$ and the first hit of $\partial C_h(v)$ backwards from $v$. The closed cubes are disjoint, so the cuts are strictly ordered. For fixed legs the intervening walks have mass at most $c/r$ by~\eqref{eq:green}. Hence
\begin{equation}\label{eq:norm-mass}
  G_U(u,v) \le \frac{c \, l_u l_v}{r}.
\end{equation}
Conversely, the first surviving leg, an arbitrary walk in $U$ between the shell sites $u',v'$ and the reversed second leg concatenate without multiplicity. The first hits from the two ends still recover the cuts even if the intervening walk re-enters either cube or revisits either leg.

For the thin crossing we use $h = \lceil 10 w r \rceil$ and restrict both shell hits to the indicated faces. We join $u'$ to $v'$ along the polygonal route with corners $u + (r/2)e_1$ and $v - (r/2)e_1$. Lemma~\ref{lem:harmonic}(3b) applies with tube width $wr$. Every site in this tube satisfies $r < y_1 < b$ and $|y_2|, |y_3| < b$, hence avoids $E$ and lies in $\cR$. By linear interpolation, every site of the join lies within sup distance $h + wr \le 12wr < 30wr$ of the defining polygonal line (using $wr \ge 1$), and both legs lie within $h < 30wr$ and inside $\cR$. Chronological erasure takes a subsequence, so every such concatenated walk erases to an admissible middle in $\cH$. Summing over legs and joins yields total weight at least $(l_u/6)(l_v/6) \, t(w)/r$. Dividing by~\eqref{eq:norm-mass} gives conditional probability at least $t(w)/(36c) \ge t(w)^3 = p$.
\end{proof}

\subsection{A hit that survives loop erasure}\label{sec:hittable}

\begin{proposition}\label{prop:hittable}
For every active exterior and every truncation $E'$ as above, the conditional probability of $\cL$ under the weight~\eqref{eq:cond-law} on $U = D \setminus E'$ is at least $p$.
\end{proposition}

\begin{proof}
A hit on the joining walk might be erased. We will find a hit on a part of the stack that survives both the rest of the join and the final leg. This time we use $h = r/1000$ in Section~\ref{sec:thin} and fix any two surviving legs stopped at their first shell hits, $u'$ on the forward face of $C_h(u)$ and $v'$ on the inward face of $C_h(v)$.

We assign weight $6^{-|X|}$ to each finite walk $X$ from $u'$ to $v'$ in the open slab $\{y : r < y_1 < b,\; |y_2|, |y_3| < b\}$, allowing earlier visits to $v'$. The total mass is at most $G(u', v') \le c/r$ by~\eqref{eq:green}. We multiply this measure by the independent law of the stopped test walk $Y$ defining $a(\cdot)$ and denote integration against the product by $\mass(\cdot)$.

We count pairs of times $(i,j)$ at which $X$ and $Y$ meet at a site $a = X_i = Y_j \in C_r(z)$. We call $(i,j)$ a \emph{successful pair} under the following conditions:
\begin{enumerate}
\item Up to time $i$, the join $X[0,i]$ stays in $\{y_1 \le z_1 + 2r\}$, and the test time $j$ strictly precedes the killing time of $Y$ at $\partial C_{10r}(z)$.
\item From the common site $a$, both the subsequent join portion $X[i, \tau_X]$ and test portion $Y[j, \tau_Y]$ reach $\partial C_{5r}(z)$ through its positive first-coordinate face $\{y_1 = z_1 + 5r\}$, staying in $\{y_1 > z_1 - 3r\}$ throughout. Moreover, writing $\sigma$ for the chronological loop erasure of the initial leg concatenated with $X[0,i]$, the \emph{least stack index} in $\sigma$ visited by $Y[j, \tau_Y]$ (including $a$) is at most the least stack index in $\sigma$ visited by $X[i, \tau_X]$.
\item After time $\tau_X$, the remainder of the join stays in $\{y_1 > z_1 + 3r\}$ until reaching $v'$.
\end{enumerate}

A successful pair forces the erasure $A$ of the entire concatenation (initial leg $\oplus$ $X$ $\oplus$ reversed final leg) to intersect $Y$ inside $C_{5r}(z)$. Indeed, let $m_X$ and $m_Y$ be the least stack indices in $\sigma$ visited by $X[i, \tau_X]$ and $Y[j, \tau_Y]$, respectively, so $m_Y \le m_X$. Since $X[i, \tau_X]$ misses all of $\sigma$ before $m_X$, the prefix $\sigma[0, m_X]$ survives through time $\tau_X$. By condition~1 the first coordinates in $\sigma$ are at most $z_1 + 2r$, whereas the rest of $X$ after $\tau_X$ and the reversed final leg lie in $\{y_1 > z_1 + 3r\}$ by condition~3 and $b - h > z_1 + 3r$. Therefore no later step can erase $\sigma[0, m_X]$, so the witness vertex $\sigma_{m_Y}$ visited by $Y$ survives in the final erasure $A$.

Let $N_*$ denote the number of successful pairs $(i,j)$. For each fixed site $a \in C_r(z)$, summing prefixes of $X$ via a tube of width $10^{-6} r$ from $u'$ through $z - 2re_1$ to $a$ gives weight at least $t_0/r$ by Lemma~\ref{lem:harmonic}(3b), and summing prefixes of $Y$ from each start in $C_r(z)$ via the straight segment to $a$ gives expected occupation (hence mass) at least $t_0/r$.

With the prefixes up to $(i,j)$ fixed, we first consider two independent ordinary walks from $a$ to their first hits of $\partial C_{5r}(z)$. By Lemma~\ref{lem:harmonic}(3a) applied to a tube of width $10^{-6} r$ toward $z + 6re_1$, each independently satisfies the positive-face exit and $\{y_1 > z_1 - 3r\}$ condition with probability at least $t_0$. Under these common constraints, exchanging the two stopped portions preserves the product of their step weights; hence at least half of their joint weight satisfies $m_Y \le m_X$. Prescribing the endpoint of the join at the outset would destroy this symmetry. Only \emph{after} the exchange do we multiply by the uniform lower bound $t_0/r$ (via a straight tube of width $10^{-6} r$ in $\{y_1 > z_1 + 3r\}$) for the remainder of $X$ from any exit site on the positive face of $\partial C_{5r}(z)$ to $v'$, while the continuation of $Y$ after $\tau_Y$ has probability $1$. For fixed $(i,j)$ the stopping times $\tau_X, \tau_Y$ are uniquely determined, and all polygonal segments have total length below $100 B r$ with ample margin inside the open slab. Summing over all $(2r+1)^3 \ge r^3$ sites $a \in C_r(z)$ yields
\begin{equation}\label{eq:first-mom-N}
  \mass(N_*) \ge r^3 \cdot \left(\frac{t_0}{r}\right)^2 \cdot \frac{t_0^2}{2} \cdot \frac{t_0}{r} = \frac{t_0^5}{2}.
\end{equation}

For the second moment we retain only the common sites $a, a' \in C_r(z)$ and the endpoints. The times $(i, i')$ on $X$ and $(j, j')$ on $Y$ admit four orderings, possibly counting ties twice on each walk. For fixed $a, a' \in C_r(z)$, summing over nonnegative gaps gives a factor $G$ for each segment. For instance, the ordering $i \le i'$ on $X$ and $j' \le j$ on $Y$ is bounded by
\[
  G(u', a) G(a, a') G(a', v') \cdot \frac{1}{|C_r(z)|} \sum_{y \in C_r(z)} G(y, a') \, G(a', a).
\]
In all four orderings, the two endpoint factors of $X$ are each at most $c/r$ by~\eqref{eq:green}, the initial averaged factor of $Y$ is at most $c^2 r^2 / r^3 = c^2/r$ by~\eqref{eq:cube-hit}, and the two intervening factors are each at most $c / (1 + \|a - a'\|)$ by~\eqref{eq:green}. Applying the final shell bound in Lemma~\ref{lem:green}(3) together with $|C_r(z)| \le 27 r^3$ gives
\begin{equation}\label{eq:second-mom-N}
  \mass(N_*^2) \le 4 \cdot \frac{c^6}{r^3} \sum_{a, a' \in C_r(z)} \frac{1}{(1 + \|a - a'\|)^2}
  \le 4 \cdot 27 \cdot 1000 \, c^6 r \le H^2 r.
\end{equation}

By Cauchy--Schwarz on the finite measure $\mass$, equations~\eqref{eq:first-mom-N} and~\eqref{eq:second-mom-N} imply
\[
  \mass(N_* > 0) \ge \frac{\mass(N_*)^2}{\mass(N_*^2)} \ge \frac{t_0^{10}}{4 H^2 r} \ge \frac{t_0^{12}}{r}.
\]
Because $N_* > 0$ implies that $Y$ hits $A$, integrating out $Y$ shows that the walk-weight integral of $a(A)$ over joins $X$ is at least $t_0^{12}/r$. Every such join lies in the open slab and hence erases to an admissible middle in $\cR$. Since the total mass of all joins is at most $c/r$, joins with $a(A) < t_0^{15}$ contribute at most $c t_0^{15} / r \le t_0^{12}/(2r)$. Thus the walk weight of joins producing $A \in \cL$ is at least $t_0^{12}/(2r)$ for every pair of surviving legs. Multiplying by $(l_u/6)(l_v/6)$ and dividing by~\eqref{eq:norm-mass} cancels $l_u l_v$ and gives conditional probability at least $t_0^{12}/(72c) \ge t(w)^3 = p$, since $w \le 2^{-100}$ implies $t(w) \le t_0^5$.
\end{proof}

\begin{remark}\label{rem:prior-cap}
The exchange uses the ordering in the proof of Lyons, Peres, and Schramm~\cite[Lemma~4.1]{LPS03}. Related persistent-capacity arguments appear in Cai, Croydon, Li, and Shiraishi~\cite[Lemma~5.4]{CCLS26} and Ganz~\cite[Lemma~4.1]{Ganz27}. Here the exterior and both endpoints are prescribed. We exchange ordinary stopped continuations \emph{before} adding the bridge tail to $v'$. The two survival factors cancel against~\eqref{eq:norm-mass}, so we can compare $\cL$ and $\cH$ on the very same exterior. No capacity estimate from those papers is needed.
\end{remark}

\section{Escape probabilities on the same exterior}\label{sec:contrast}

Both classes have positive mass on the same exterior. We compare the losses in escape probability on inserting each middle between the two exterior pieces. This avoids division by an escape probability that might vanish.

For an active scale with local origin $x$, let $e$ and $e^-$ denote the probabilities that simple random walk from $x$ avoids $P$ at positive times up to and including its first hit of $\partial C_R$ and $\partial C_{r/4}$, respectively. For the suffix we use the avoidance function on $D$ given by
\[
  h(y) := \Prob^y\{X[0, T_X) \cap F = \varnothing\}, \qquad
  M := \max_{C_s} h, \qquad M^+ := \max_{C_{2b}} h.
\]
All of $e, e^-, h, M, M^+$ are computed in the original domain $D$ with the full exterior $(P, F)$. Let $q_0$ be the probability that a walk from $x$ avoids $P \cup F$ at positive times until exiting $D$; stopping at the first hit of $\partial C_R$ yields $q_0 \le e M$. We call the exterior \emph{good} if
\begin{equation}\label{eq:good-ext}
  e^- \le K e, \qquad M^+ \le K M.
\end{equation}

\begin{proposition}[Pointwise escape contrast]\label{prop:contrast}
If an active exterior is good in the sense of~\eqref{eq:good-ext}, then for every low middle $A_{\cL} \in \cL$ and every high middle $A_{\cH} \in \cH$ in that exterior, their full escape probabilities $q_{\cL} = q(P \oplus A_{\cL} \oplus F)$ and $q_{\cH} = q(P \oplus A_{\cH} \oplus F)$ satisfy
\begin{equation}\label{eq:contrast}
  q_{\cL} \le (1 - d) q_{\cH}.
\end{equation}
\end{proposition}

\begin{proof}
For a lower bound on $q_0 - q_{\cL}$ we transfer the test walk's hitting estimate to the inner shell. For $A_{\cL} \in \cL$, set $D_0 := C_{10r}(z) \cap A_{\cL}$ and let the common killing region be $V := C_{b/2} \setminus C_r$. From any site $y_0 \in \partial C_R$ to any site $y \in D_0$, equation~\eqref{eq:killed-green} gives $G_{C_{b/2}}(y_0, y) \ge c^{-2}/R$, while killing at $C_r$ subtracts at most $(c^3 r/R)(c/R)$ by~\eqref{eq:cube-hit} and~\eqref{eq:green}; hence $G_V(y_0, y) \ge c^{-2}/(2R)$. On the other hand, from the uniform start on $C_r(z)$, the Green function $G_V(\mathrm{Unif}(C_r(z)), y)$ is bounded above by $G(\mathrm{Unif}(C_r(z)), y) \le c^2/r$ by~\eqref{eq:cube-hit}.

For any finite region $V$ and any subset $D_0 \subset V$, decomposing according to the last visit to $D_0$ before exiting $V$ expresses the hitting probability as
\[
  \Prob^{\nu}\{\text{hit } D_0 \text{ before exiting } V\}
  = \sum_{y \in D_0} G_V(\nu, y) \, \Prob^y\{\text{no positive visit to } D_0 \text{ before exiting } V\}.
\]
Because the no-return factor decreases when $V$ is enlarged, both starting distributions must be compared inside the \emph{same} region $V$. Since $C_{10r}(z) \subset V$, the uniform-start hitting probability of $D_0$ before exiting $V$ is at least $a(A_{\cL}) \ge t_0^{15}$. Comparing the two Green kernels term by term therefore yields
\[
  \inf_{y_0 \in \partial C_R} \Prob^{y_0}\{\text{hit } D_0 \text{ before exiting } V\}
  \ge \frac{c^{-2}/(2R)}{c^2/r} \, t_0^{15} = \frac{t_0^{15} r}{2 c^4 R}.
\]
To continue from a hit at $y \in D_0 \subset C_s$, we use harmonicity of the nonnegative function $h$ on $C_{3Hs}$ (since $3Hs < b$ and $F \cap C_{b-1}=\emptyset$). Harnack's inequality~\eqref{eq:harnack} yields $h(y) \ge H^{-3} M$. Paths counted in $h(y)$ that also hit $P \subset C_r$ have probability at most $(c^3 r/R) M$ by~\eqref{eq:cube-hit} and the strong Markov property at the first hit of $P$, leaving exterior-avoidance probability at least $(H^{-3} - c^3 r/R) M \ge M / (2H^3)$. A walk from $x$ that reaches $\partial C_R$ avoiding $P$ (probability $e$), then hits $D_0$ before exiting $V$ (neither $P$ nor $F$ intersects $V$), and subsequently avoids $P \cup F$ until exiting $D$ contributes to $q_0 - q_{\cL}$ regardless of any earlier hit of $A_{\cL}$. Thus
\begin{equation}\label{eq:low-loss}
  q_0 - q_{\cL} \ge e \, \frac{t_0^{15} r}{2 c^4 R} \, \frac{M}{2 H^3}
  = e M \, \frac{t_0^{15}}{4 c^4 H^{13}} \ge 4 d \, e M,
\end{equation}
using $R = H^{10} r$ and $16 c^4 H^{13} t_0^5 \le 1$ from~\eqref{eq:params}.

For the upper bound on $q_0 - q_{\cH}$ with $A_{\cH} \in \cH$, we claim that from $y_0 \in \partial C_{r/4}$ the probability of ever hitting the $30wr$-tube defining $\cH$ is at most
\begin{equation}\label{eq:tube-hit}
  \frac{H^2 B}{\log(1/w)}.
\end{equation}
Pushing sup-norm length measure on the polygonal line to nearest lattice sites gives a measure $\nu$ of mass at most $4Br$. Since the line has first coordinate at least $r$, the shell $\partial C_{r/4}$ is at sup distance at least $r/2$ from $\operatorname{supp}(\nu)$. Hence~\eqref{eq:green} gives $G\nu(y_0) \le 4Br \cdot 2c/r = 8cB$. Conversely, from a point on the line nearest to $y$ in the $30wr$-tube, the line extends at least $r/2$ in one direction. At length $l$ along it the rounded site is within sup distance $30wr + l + 1$ of $y$. Thus by~\eqref{eq:green},
\[
  G\nu(y) \ge c^{-1} \int_0^{r/2} \frac{dl}{30wr + l + 2}
  \ge \frac{\log(1/w)}{2c},
\]
using $wr \ge 1$ and $w \le 2^{-100}$. Since $G\nu(y_0)$ is the expected total $\nu$-mass accumulated along the walk and is at least the hitting probability times $\inf_{\text{tube}} G\nu$, we obtain the hitting bound $16 c^2 B / \log(1/w) \le H^2 B / \log(1/w)$, proving~\eqref{eq:tube-hit}.

Any walk contributing to $q_0 - q_{\cH}$ must reach $\partial C_{r/4}$ avoiding $P$ (probability $e^-$), then hit the $30wr$-tube inside $C_{2b}$, and finally avoid $F$ from that first hit (probability at most $M^+$). Using~\eqref{eq:good-ext},~\eqref{eq:tube-hit}, and the choice of $w$ in~\eqref{eq:params}, we obtain
\begin{equation}\label{eq:high-loss}
  q_0 - q_{\cH} \le e^- M^+ \, \frac{H^2 B}{\log(1/w)} \le d \, e M.
\end{equation}
Subtracting~\eqref{eq:high-loss} from~\eqref{eq:low-loss} gives $q_{\cH} - q_{\cL} \ge 3d \, e M \ge d \, q_{\cH}$ since $q_{\cH} \le q_0 \le e M$, which proves~\eqref{eq:contrast} (including when $q_{\cH} = 0$, without dividing by zero).
\end{proof}

\begin{remark}\label{rem:shielding}
Without the interior separation and good-exterior conditions~\eqref{eq:good-ext}, strict escape contrast can fail even for genuine LERW paths. On $B(0,2)$, a simple exit path can enclose all six neighbors of $0$ so that $q = 0$ identically; on a finite two-row lattice strip $\{0,\dots,7\} \times \{0,1\} \times \{0\}$, an earlier detour can screen a downstream detour so that both paths share the exact positive escape probability $q = 7/9$. Both finite examples are verified explicitly in \texttt{verify.py}.
\end{remark}

\section{Local marks and the effect of distant deletions}\label{sec:locality}

The escape comparison holds with the entire exterior fixed. If we also used that exterior to decide which crossings to mark, changing one middle could change every mark. We therefore compute the marking probabilities from the window $[r/J, Jb]$. Since a mark may be very rare, we seek an error small relative to its probability, uniformly in the number of vertices in the middle.

\subsection{Distant deletions}\label{sec:distant}

\begin{lemma}[Cardinality-independent determinant locality]\label{lem:det-loc}
Let $U \subset D$ be finite, let $A \subset U \cap \cR$, and let $T' \subset U \cap (C_{r/J} \cup C_{Jb}^c)$. Then
\begin{equation}\label{eq:det-loc}
  1 \le \frac{F_U(A)}{F_{U \setminus T'}(A)} \le \exp\!\left(\frac{2 H^2}{J}\right).
\end{equation}
\end{lemma}

\begin{proof}
If $A = \varnothing$ or $T' = \varnothing$, the ratio equals $1$. Otherwise let $H_{A T'}$ be the matrix of first-hit distributions on $T'$ for walks started in $A$ and killed on exiting $U$, and define $H_{T' A}$ symmetrically; put $N := H_{A T'} H_{T' A}$. Writing $G_{XY}$ for the $X \times Y$ submatrix of $G_U$, block elimination on $I - P_U$ (eliminating $U \setminus A$ and inverting the Schur complement) gives $F_U(A) = \det G_{AA}$. By the strong Markov property at the first hit of $T'$ and of $A$, we have $G_{A T'} = H_{A T'} G_{T' T'}$, $G_{T' A} = H_{T' A} G_{AA}$, and
\[
  G_{U \setminus T'}\big|_{A \times A} = G_{AA} - H_{A T'} G_{T' A} = (I - N) G_{AA}.
\]
Applying the same determinant formula on $U \setminus T'$ yields $F_U(A) / F_{U \setminus T'}(A) = 1 / \det(I - N)$.

Every row sum of $N$ is at most $H/J$: from any $a \in A \subset \cR$, hitting $T' \cap C_{r/J}$ costs at most $2c^3/J$ by~\eqref{eq:cube-hit}, while from $T' \cap C_{Jb}^c$ returning to $A \subset C_{2b}$ also costs at most $2c^3/J$, giving row sums at most $4c^3/J \le H/J$. A row-sum bound alone would grow with $|A|$ when estimating $\tr N^k$. To eliminate any dependence on $|A|$, we prove the column-supremum estimate
\begin{equation}\label{eq:col-sup}
  \sum_{a \in A} \sup_{a' \in A} N(a', a) \le \frac{H^2}{J}.
\end{equation}
The entries of $H_{T' A}$ are bounded by the corresponding unkilled hitting probabilities $h_a(y) = \Prob^y\{\text{first hit of } A \text{ is at } a\}$, which are nonnegative, harmonic off $A$, and satisfy $\sum_{a \in A} h_a(y) \le 1$. For $y \in C_{r/J}$, applying~\eqref{eq:mean-val} with $s' = \lfloor r/10 \rfloor$ (so $C_{3s'}(y)$ is disjoint from $A \subset \{r/2 \le \|w\|\}$) gives $h_a(y) \le c^2 (s')^{-3} \sum_{w \in C_r} h_a(w)$; summing over $a \in A$ gives $\sum_{a \in A} \sup_{y \in C_{r/J}} h_a(y) \le c^2 (s')^{-3} |C_r| \le c^3$.

For $y \in C_{Jb}^c$, returning to $A$ requires first hitting $\partial C_{6b}$ (probability at most $6c^3/J$ by~\eqref{eq:cube-hit}), and from any $y_1 \in \partial C_{6b}$ applying~\eqref{eq:mean-val} with radius $b$ bounds $h_a(y_1)$ by $c^2 b^{-3} \sum_{w \in C_{8b}} h_a(w)$, whose sum over $a \in A$ is again at most $c^3$. Combining the inner part (first hit $\le 2c^3/J$ times $\sum \sup h_a \le c^3$) and outer part (return to $\partial C_{6b}$ $\le 6c^3/J$ times $\sum \sup h_a \le c^3$) yields $8c^6/J \le H^2/J$, proving~\eqref{eq:col-sup}.

By induction on $k \ge 1$, bounding the first $k-1$ matrix products by the row-sum bound $H/J$ and the final column by~\eqref{eq:col-sup} gives $\tr(N^k) \le (H/J)^{k-1} H^2/J$, uniformly in $|A|$. For $0 \le t \le 1$, the geometric series $(I - tN)^{-1} = \sum_{j \ge 0} t^j N^j$ converges uniformly (since $H/J < 1/2$), so $\det(I - tN) > 0$ by continuity and integrating $-\frac{d}{dt}\log\det(I - tN) = \tr((I - tN)^{-1} N)$ gives
\[
  -\log \det(I - N) = \sum_{k=1}^{\infty} \frac{\tr(N^k)}{k} \le \frac{2 H^2}{J},
\]
with all traces nonnegative. This proves~\eqref{eq:det-loc}. In the application with $U = D \setminus E'$ and $T' = E \setminus E'$, the parameters~\eqref{eq:params} guarantee $r/J \ge 1$ (since the exponent of $2$ in $1/w$ exceeds $K \ge L > J$).
\end{proof}

\subsection{Local thinning and fiber invariance}\label{sec:marks}

For finitely many scales in geometric progression with ratio $L$, we extend $\sfP$ by two independent $\mathrm{Unif}[0,1]$ variables per scale, all independent of one another and of the walk. The marks satisfy $I_i^- = I_i^+ = 0$ at inactive scales. At an active scale $i$ we put
\[
  E'_i := E_i \cap \{y : r_i/J \le \|y\| \le J b_i\}
\]
(in local coordinates relative to $x$), and let $\pi_{\cL}, \pi_{\cH}$ be the probabilities of $\cL_i, \cH_i$ computed by normalizing~\eqref{eq:cond-law} over the same admissible list with $U = D \setminus E'_i$. By Lemma~\ref{lem:thin} and Proposition~\ref{prop:hittable}, $\pi_{\cL}, \pi_{\cH} \ge p$, and both are deterministic functions of $x$, $D$, the endpoints $(u_i, v_i)$, and the local exterior $E'_i$. We put $I_i^- = 1$ if $\cL_i$ occurs and its associated uniform variable is at most $p / \pi_{\cL}$ (and $0$ otherwise), and $I_i^+ = 1$ if $\cH_i$ occurs and its associated uniform variable is at most $p / \pi_{\cH}$ (and $0$ otherwise). Let $A_i$ be the indicator that scale $i$ is active.

\begin{proposition}[Calibrated marks and fiber invariance]\label{prop:marks}
Condition on $x$, $A_i = 1$, the full exterior $(P_i, F_i)$ at scale $i$, and all uniform variables at scales $j \ne i$. Then:
\begin{enumerate}
\item Both conditional mark probabilities satisfy
\begin{equation}\label{eq:mark-cal}
  \left(1 - \frac{\sigma}{100}\right) p \le \sfP(I_i^{\pm} = 1 \mid \text{fiber}_i) \le \left(1 + \frac{\sigma}{100}\right) p.
\end{equation}
\item If the exterior $(P_i, F_i)$ is good in the sense of~\eqref{eq:good-ext}, then
\begin{equation}\label{eq:tilted-fiber}
  \sfE[q I_i^- \mid \text{fiber}_i] \le \left(1 - \frac{d}{2}\right) \sfE[q I_i^+ \mid \text{fiber}_i].
\end{equation}
\item Resampling the active middle $A$ at scale $i$ within~\eqref{eq:active} leaves unchanged: (a) the activity indicator $A_j$, middle, and marks $I_j^{\pm}$ of every scale $j \ne i$; (b) the inner data $(e_j^-, e_j)$ for every smaller scale $j < i$; and (c) the outer data $(M_j^+, M_j)$ for every larger scale $j > i$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:det-loc} with $U = D \setminus E'_i$ and $T' = E_i \setminus E'_i$, restoring the full exterior in~\eqref{eq:cond-law} multiplies each weight by a factor in $[\exp(-2H^2/J), 1]$. Thus the true probabilities of $\cL_i$ and $\cH_i$ differ from $\pi_{\cL}$ and $\pi_{\cH}$ by factors in $[\exp(-2H^2/J), \exp(2H^2/J)]$. Thinning with probability $p/\pi_{\cL}$ or $p/\pi_{\cH}$ gives mark probabilities in $[p e^{-\varepsilon}, p e^{\varepsilon}]$, where $\varepsilon = 2H^2/J \le \sigma/1000$. Since $e^{\varepsilon} - 1 \le 2\varepsilon \le \sigma/500$, this proves~\eqref{eq:mark-cal}. The error is relative, so $\varepsilon$ need not be smaller than $p$.

For~\eqref{eq:tilted-fiber}, on a good exterior Proposition~\ref{prop:contrast} gives $q(A) \le (1-d) q(A')$ for every $A \in \cL_i$ and $A' \in \cH_i$. Combining this pointwise comparison with~\eqref{eq:mark-cal} and the inequality $(1-d)\frac{1+\sigma/100}{1-\sigma/100} \le 1 - d/2$ (since $\sigma \le d/4000$) yields~\eqref{eq:tilted-fiber}.

For item~3, let the active middle at scale $i$ vary in $\cR_i$. If $j<i$, both $\cR_i$ and the suffix from $v_i$ lie outside $C_{b_j}$, so even the last $b_j$ hit precedes the change. If $j>i$, the prefix through $u_i$ and $\cR_i$ lie strictly inside $C_{r_j}$, so even the first $r_j$ hit follows it. Thus every other middle, active or not, is unchanged, as are the smaller prefixes and larger suffixes. Since $L>4JB$, the changed ring misses every other local window. Hence the local exterior sets, the admissible lists and, with the other uniforms fixed, all other marks are unchanged. The smaller inner data and larger outer data depend only on the preserved prefixes and suffixes, respectively.
\end{proof}

\section{How many scales are active?}\label{sec:active}

The marking rule says nothing about how often the erased path crosses an annulus in the prescribed way. We look for crossings on the raw walk. For each such crossing, we must control both the order of the visits within the annulus and the effect of later returns. For sufficiently large $n$ we use the radii
\[
  m := \left\lfloor \frac{\log n}{4 \log L} \right\rfloor, \qquad
  r_i := r_* L^{i-1} \quad (1 \le i \le m+1), \qquad
  b_i := B r_i.
\]
The first $m$ scales carry the marks; the extra radius allows us to test the last crossing. A starting site $x \in D$ is \emph{bulk} if $\|x\| \ge n^{3/4}$ (in original coordinates) and $\ell(x) = \dist_\infty(x, D^c) \ge n^{3/4}$. Since $r_{m+1} \le r_* n^{1/4}$, taking $n$ sufficiently large so that $m \ge 1$, $10 H J B r_* n^{1/4} < n^{3/4}$, and $n^{3/4} < n/10$ ensures that $C_{2Jb_m}(x) \subset D$, $C_{3H r_{m+1}}(x) \subset D$, and $0 \notin C_{2Jb_m}(x) \cup C_{3H r_{m+1}}(x)$ for every bulk $x$. For nonbulk $x$, we set all activities $A_i$ and marks $I_i^{\pm}$ to $0$.

\begin{lemma}[Boundary-weighted nonbulk bounds]\label{lem:nonbulk}
There exists an absolute constant $C < \infty$ such that for all sufficiently large $n$,
\begin{equation*}
  \sfE[\ell^{-1}] \le C n^{-1}, \qquad
  \sfE[\ell^{-1} 1_{\{x \text{ nonbulk}\}}] \le C n^{-5/4}. \tag{23a}\label{eq:nonbulk}
\end{equation*}
\end{lemma}

\begin{proof}
We first show that $G_D(x,0) \le C \ell(x) / n^2$ whenever $|x|_2 \ge 3n/4$. We project a walk from $x$ onto the unit vector $x/|x|_2$, stopping upon exiting $D$ or when the projection first drops to at most $n/2$. Summing zero-mean conditional increments and applying bounded convergence shows that the stopped projection has mean $|x|_2$, while its value on exiting $D$ is at most $n+1$. Hence the probability of reaching projection at most $n/2$ before exiting $D$ is at most $(n+1 - |x|_2) / (n+1 - n/2)$. Reaching $0$ requires this event, and at that stopping time the walk still lies at Euclidean distance at least $n/2 - 1$ from $0$; combining with~\eqref{eq:green} and $n - |x|_2 \le \sqrt{3}\, \ell(x)$ yields $G_D(x,0) \le C \ell(x)/n^2$.

In the complementary region $|x|_2 < 3n/4$, we have $\ell(x) \ge n/(4\sqrt{3})$. Summing $G_D(x,0)/(Z \ell(x))$ over all $x \in D$ (using $Z \ge n^2$ and $|D| \le 27 n^3$) gives $\sfE[\ell^{-1}] \le C n^{-1}$.

There are two contributions from nonbulk sites. Those with $\ell(x) < n^{3/4}$ satisfy $|x|_2 \ge n - \sqrt{3}\, n^{3/4}$; surrounding them with disjoint unit cubes between radii $n - \sqrt{3}\, n^{3/4} - 2$ and $n + 2$ shows there are $O(n^{11/4})$ such sites, each contributing $G_D(x,0)/(Z \ell(x)) = O(n^{-4})$, for a total of $O(n^{-5/4})$. Sites with $\|x\| < n^{3/4}$ satisfy $\ell(x) \ge n/2$, and their total Green mass $\sum_{\|x\| < n^{3/4}} G_D(x,0)$ is $O(n^{3/2})$ by~\eqref{eq:cube-hit}, contributing $O(n^{3/2} / (n^2 \cdot n)) = O(n^{-3/2})$. This proves~\eqref{eq:nonbulk}.
\end{proof}

\begin{proposition}[Exponential tail for active scales]\label{prop:active-count}
Uniformly over every bulk start $x \in D$,
\begin{equation}\label{eq:active-count}
  \sfP\!\left\{\sum_{i=1}^{m} A_i < f m \,\middle|\, x\right\} \le 2 e^{-g m / 16}.
\end{equation}
\end{proposition}

\begin{proof}
The crossings are easiest to locate on the unerased walk $W$ from $x$ to $0$ in $D$ under the normalized measure of Section~\ref{sec:moments}. Conditional on a stopped prefix of $W$ ending at $y$ prior to termination at $0$, the total weight of continuations is $G_D(y,0)$. Consequently a further segment stopped at $\tau$ before termination has the ordinary walk weight multiplied by $G_D(W_\tau, 0) / G_D(y,0)$. Because $G_D(\cdot, 0)$ is positive and harmonic on $C_{3H r_{m+1}}(x)$ (which omits $0$), Harnack's inequality~\eqref{eq:harnack} implies that for all $y, y' \in C_{r_{m+1}}(x)$,
\[
  H^{-3} \le \frac{G_D(y', 0)}{G_D(y, 0)} \le H^3.
\]

Let $T_i$ be the first hitting time of $\partial C_{r_i/4}(x)$ by the raw walk $W$ ($1 \le i \le m+1$); these occur in strict order before termination at $0$. A \emph{trial success} on $[T_i, T_{i+1}]$ ($1 \le i \le m$) consists of three successive events:
\begin{enumerate}
\item The walk follows the ordered tube of Lemma~\ref{lem:harmonic}(3a) along a single two-segment route from $W_{T_i}$ via $(r_i/2)e_1$ to $3b_i e_1$ in local coordinates, with width $10^{-6}r_i$. It hits the successive cubes in order, each before leaving its killing cube. The bend need not be visited. The stopping site is within $10^{-7}r_i$ of the far endpoint.
\item From that actual stopping site the walk follows an ordered tube to $Hb_i e_1$, with radius parameter $b_i$, width $b_i/10$ and length at most $2Hb_i<100Bb_i$. It stops within $b_i/100$ of this endpoint.
\item From that second stopping site, the walk reaches $\partial C_{r_{i+1}/4}(x)$ without returning to $C_{2b_i}(x)$.
\end{enumerate}
For ordinary walk the first tube event has probability at least $t_0$. The second stays outside $C_{2b_i}(x)$ and has conditional probability at least $t_0$. Both lie strictly inside $C_{r_{i+1}/4}(x)$. The no-return probability is at least $1 - c^3 (2b_i)/(H b_i - b_i/100) \ge 1/2$ by~\eqref{eq:cube-hit}. The Green ratio is at least $H^{-3}$, so trial success has probability at least $H^{-3} t_0^2 / 2 \ge g$ given the prefix up to $T_i$.

The order of the cube hits prevents a long backtrack within the tube. Before $T_i$ the path stays in $C_{r_i/4}(x)$; the first part of the route stays in $C_{0.51r_i}(x)$. On the axial part the rounded centers have nondecreasing first coordinate. With $l=\lfloor 10^{-6}r_i/(100H)\rfloor$, the walk stays within $3Hl+1$ of its current center. Its first coordinate can therefore drop by at most $6Hl+2<10^{-5}r_i$ between any two ordered axial times. All hits of the two shells are consequently in the face patches of~\eqref{eq:active}. From the first $r_i$ hit to the last $b_i$ hit the radius stays above $r_i/2$ by the drop bound and below $2b_i$ by the same bound applied backwards from the last hit. The second tube and the no-return step cannot add any shell hits. If there is no return to $C_{2b_i}(x)$ after $T_{i+1}$ either, the ordered nearest-neighbor subsequence forming $\eta$ must still cross both shells. Its two cuts fall within those raw extrema, so $A_i=1$.

Let $V$ count the number of trial successes among $1 \le i \le m$. Iterating the conditional bound gives $\sfE[e^{-V} \mid x] \le (1 - g(1 - e^{-1}))^m$, whence Markov's inequality and $e > 5/2$ yield
\[
  \sfP(V < g m / 2 \mid x) \le e^{gm/2} \big(1 - \tfrac{3}{5} g\big)^m \le e^{-gm/10}.
\]
A later segment can undo several successes at once. To measure how far back it reaches, for each $2 \le j \le m+1$ let $D_j$ be the maximum of $0$ and all $j - i$ ($1 \le i < j$) such that segment $[T_j, T_{j+1}]$ visits $C_{2b_i}(x)$, where the final segment ($j = m+1$) runs from $T_{m+1}$ all the way to termination at $0$ (including any return after an earlier visit to $0$). Conditional on the history up to $T_j$, for $1 \le k < j$ the probability of visiting $C_{2b_{j-k}}(x)$ from radius $r_j/4$ is at most $H^3 \cdot c^3 (2b_{j-k}) / (r_j/4) = 8 H^3 c^3 B L^{-k}$ by~\eqref{eq:cube-hit} and the Harnack ratio bound at the hit (and $0$ for $k \ge j$). Therefore
\[
  \sfE[e^{D_j} \mid \text{prefix to } T_j, \, x]
  \le 1 + 8 H^3 c^3 B \sum_{k=1}^{\infty} \left(\frac{3}{L}\right)^k
  \le 1 + \frac{g}{100}
\]
by~\eqref{eq:params}. Iterating over $j = 2, \dots, m+1$ yields $\sfP(\sum_{j=2}^{m+1} D_j > gm/4 \mid x) \le e^{-gm/4} (1 + g/100)^m \le e^{-gm/5}$. Each segment $j$ can spoil at most $D_j$ earlier successes, so $\sum_{i=1}^m A_i \ge V - \sum_{j=2}^{m+1} D_j$. Since $f = g/4$, a union bound gives~\eqref{eq:active-count}.
\end{proof}

\section{Defective scales and concentration in opposite orders}\label{sec:two-orders}

The two conditions on a good exterior compare avoidance probabilities at different radii. Each failure costs a factor in one of two telescoping products. We distinguish inner and outer failures because their products run in opposite directions. At inactive scales, including nonbulk starts, we put $B_i^-=B_i^+=G_i=0$ without evaluating exterior data. At active scales we set
\[
  B_i^- := 1_{\{e_i^- > K e_i\}}, \qquad B_i^+ := 1_{\{M_i^+ > K M_i\}},
  \qquad G_i := (1-B_i^-)(1-B_i^+).
\]

\begin{lemma}[Telescoping bound on defective scales]\label{lem:telescoping}
For every erased path $\eta$ with $q(\eta) \ge n^{-1}$,
\begin{equation}\label{eq:telescoping}
  \sum_{i=1}^{m} B_i^- \le \sigma m, \qquad \sum_{i=1}^{m} B_i^+ \le \sigma m.
\end{equation}
\end{lemma}

\begin{proof}
For successive active scales $i < j$, the prefixes satisfy $P_i \subset P_j$ while $r_i/4 < R_i < r_j/4 < R_j$, so avoiding $P_j$ to a larger radius is more restrictive than avoiding $P_i$ to a smaller radius. In the opposite direction the suffixes satisfy $F_j \subset F_i$, so $h_i \le h_j$ pointwise, while $C_{s_i} \subset C_{2b_i} \subset C_{s_j} \subset C_{2b_j}$ and $q \le h_i(x) \le M_i$. Hence
\[
  1 \ge e_i^- \ge e_i \ge e_j^- \ge e_j \ge q, \qquad
  q \le M_i \le M_i^+ \le M_j \le M_j^+ \le 1.
\]
When $q \ge n^{-1}$, every entry in both chains is positive, so multiplying the ratios $e_i^-/e_i > K$ (resp.\ $M_i^+/M_i > K$) across defective scales yields $K^{\sum B_i^\pm} \le q^{-1} \le n$. Taking logarithms and using $K = L^{\lceil 100/\sigma \rceil}$ and $m = \lfloor \log n / (4 \log L) \rfloor \ge 1$ gives $\sum B_i^\pm \le \log n / \log K \le 4(m+1)\sigma / 100 \le \sigma m$.
\end{proof}

There may be more defective scales than marks. We need an upper bound on the number of low marks lost on these scales, since discarding high marks only increases the signed count. We write $a := \sum_{i=1}^m A_i$ and $N^\pm := \sum_{i=1}^m I_i^\pm$.

\begin{proposition}[Two-order exponential concentration]\label{prop:conc}
Uniformly over every bulk start $x \in D$, apart from an event of $\sfP(\cdot \mid x)$-probability at most $6 e^{-\rho m}$, the following four estimates hold simultaneously:
\begin{equation}\label{eq:conc}
\begin{split}
  |N^- - p a| &\le \sigma p m, \qquad |N^+ - p a| \le \sigma p m, \\
  \sum_{i=1}^{m} B_i^- I_i^- &\le p \sum_{i=1}^{m} B_i^- + \sigma p m, \qquad
  \sum_{i=1}^{m} B_i^+ I_i^- \le p \sum_{i=1}^{m} B_i^+ + \sigma p m.
\end{split}
\end{equation}
\end{proposition}

\begin{proof}
For a bulk start $x$ we order the factors in each exponential moment so that the last resampling preserves the preceding factors. We pair weights $U_i \in \{0,1\}$ and marks $I_i \in \{I_i^-, I_i^+\}$ as follows:
\begin{itemize}
\item $U_i = A_i$ with $I_i = I_i^-$ or $I_i = I_i^+$ (in increasing order $1, \dots, m$);
\item $U_i = B_i^-$ with $I_i = I_i^-$ in \emph{increasing} order $1, \dots, m$;
\item $U_i = B_i^+$ with $I_i = I_i^-$ in \emph{decreasing} order $m, \dots, 1$.
\end{itemize}
With the scales ordered as $i_1, \dots, i_m$, suppose $|\lambda| \le 1$. On an active fiber at $i_k$, the weight $U_{i_k}$ is fixed by the exterior $(P_{i_k}, F_{i_k})$ and activity. The bound $e^u \le 1 + u + u^2$ for $|u| \le 1$ and~\eqref{eq:mark-cal} give
\[
  \sfE\!\left[\exp\big\{\lambda U_{i_k}(I_{i_k} - p)\big\} \,\middle|\, \text{fiber}_{i_k}\right]
  \le 1 + \frac{|\lambda| \sigma p}{100} + \lambda^2
  \le \exp\!\left(\frac{|\lambda| \sigma p}{100} + \lambda^2\right).
\]

The conditioning fields need not be nested. For $k = 1, \dots, m$ let $E_k := \sfE[\prod_{r=1}^k \exp\{\lambda U_{i_r}(I_{i_r} - p)\} \mid x]$. We split $E_k$ over $\{A_{i_k} = 0\}$ and $\{A_{i_k} = 1\}$. On $\{A_{i_k} = 0\}$, $U_{i_k} = 0$, so the $k$th factor is $1$. On $\{A_{i_k} = 1\}$ we condition on $\text{fiber}_{i_k}$, fixing the exterior at $i_k$ and the other uniforms. By Proposition~\ref{prop:marks}(3), each factor with $r < k$ is fixed: $A_{i_r}$ and $I_{i_r}^{\pm}$ in either order, $B_{i_r}^-$ in increasing order and $B_{i_r}^+$ in decreasing order. On $\text{fiber}_{i_k}$ the product over $r < k$ thus comes out of the conditional expectation. Bounding the $k$th factor and adding back the part on $\{A_{i_k} = 0\}$ gives
\[
  E_k \le \exp\!\left(\frac{|\lambda| \sigma p}{100} + \lambda^2\right) E_{k-1}.
\]
Thus $E_m \le \exp(m(|\lambda|\sigma p / 100 + \lambda^2))$. With $\lambda = \pm \sigma p / 4$, Markov's inequality bounds each tail for $N^- - pa$ and $N^+ - pa$ and each upper tail for low marks on defective scales by
\[
  \exp\!\left(-\sigma^2 p^2 m \left(\frac{1}{4} - \frac{1}{400} - \frac{1}{16}\right)\right)
  \le e^{-\rho m},
\]
since $\rho = \sigma^2 p^2 / 100$. The union bound proves~\eqref{eq:conc}. For nonbulk starts all terms in~\eqref{eq:conc} vanish.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:finish}

Let $\cE$ be the event that $x$ is nonbulk, or $x$ is bulk and $a < f m$, or~\eqref{eq:conc} fails. We combine Lemma~\ref{lem:nonbulk} with Propositions~\ref{prop:active-count} and~\ref{prop:conc}, the latter two applied at each bulk start $x$. This gives
\begin{equation}\label{eq:exc-tail}
  \sfE[\ell^{-1} 1_{\cE}]
  \le C n^{-1}\big(n^{-1/4} + 2 e^{-gm/16} + 6 e^{-\rho m}\big)
  \le C' n^{-1 - \rho / (4 \log L)},
\end{equation}
where $C'$ is an absolute constant (depending on the fixed parameters in~\eqref{eq:params}) and we used $\rho < g/16$ and $m = \lfloor \log n / (4 \log L) \rfloor$.

We discount the high marks in the signed count
\[
  W := \sum_{i=1}^{m} G_i \left[ I_i^- - \left(1 - \frac{d}{2}\right) I_i^+ \right].
\]
For each $i$, $G_i$ is fixed on active fibers at $i$ and vanishes otherwise. Averaging~\eqref{eq:tilted-fiber} over good active fibers and summing over $i = 1, \dots, m$ gives
\[
  \sfE[q W] \le 0.
\]
On the typical event $A_0 := \cE^c \cap \{q \ge n^{-1}\}$, we have $a \ge f m$, $\sum B_i^\pm \le \sigma m$ by Lemma~\ref{lem:telescoping}, and the four bounds in~\eqref{eq:conc}. Since $G_i \ge A_i - B_i^- - B_i^+$, the number of low marks on good scales satisfies
\[
  \sum_{i=1}^{m} G_i I_i^- \ge N^- - \sum_{i=1}^{m} B_i^- I_i^- - \sum_{i=1}^{m} B_i^+ I_i^-
  \ge p a - \sigma p m - 2(p \sigma m + \sigma p m) = p a - 5 \sigma p m,
\]
whereas $\sum_{i=1}^m G_i I_i^+ \le N^+ \le p a + \sigma p m$. Using $a \ge f m$ and $\sigma = df/1000$, we obtain on $A_0$:
\begin{equation}\label{eq:signed-typical}
  W \ge (p a - 5 \sigma p m) - \left(1 - \frac{d}{2}\right)(p a + \sigma p m)
  \ge \left(\frac{df}{2} - 6\sigma\right) p m
  = 494 \sigma p m \ge \sigma p m.
\end{equation}
But $W \ge -m$ everywhere. Combining $\sfE[qW] \le 0$ with~\eqref{eq:signed-typical} gives
\[
  \sigma p m \, \sfE[q 1_{A_0}] \le m \, \sfE[q 1_{A_0^c}],
\]
and dividing by $m$ gives $\sfE[q 1_{A_0}] \le (\sigma p)^{-1} \sfE[q 1_{A_0^c}]$. Adding $\sfE[q 1_{A_0^c}]$ to both sides and noting $A_0^c \subset \{q < n^{-1}\} \cup \cE$, we apply H\"older's inequality with conjugate exponents $(3, 3/2)$ to $(\ell^{2/3} q)(\ell^{-2/3} 1_{\cE})$:
\begin{equation}\label{eq:final-holder}
\begin{aligned}
  \mu = \sfE[q] &\le \left(1 + \frac{1}{\sigma p}\right) \big(n^{-1} + \sfE[q 1_{\cE}]\big) \\
  &\le \left(1 + \frac{1}{\sigma p}\right) \left(n^{-1} + \big(\sfE[\ell^2 q^3]\big)^{1/3} \big(\sfE[\ell^{-1} 1_{\cE}]\big)^{2/3}\right)
  \le C'' n^{-1/3 - \delta}.
\end{aligned}
\end{equation}
Indeed, the stronger estimate $\sfE[\ell^2q^3]\le27n$ proved in Proposition~\ref{prop:third-moment} and~\eqref{eq:exc-tail} bound the H\"older product by
\[
  C n^{1/3} n^{-2/3-\rho/(6\log L)}=C n^{-1/3-\rho/(6\log L)}.
\]
The analytic saving $\rho/(6\log L)$ exceeds the rational $\delta=\rho/(100L)$, which is also less than $2/3$. This proves~\eqref{eq:final-holder}.

Finally, Proposition~\ref{prop:third-moment} and $Z \le (n+1)^2$ yield $\E M_n = Z \mu \le C n^{5/3 - \delta}$ for all sufficiently large $n$. Since $M_n \le T$ and $\E T\le(n+1)^2$, adjusting $C$ covers all $n\ge2$, proving Theorem~\ref{thm:main}. \hfill\qedsymbol

\begin{proof}[Proof of Corollary~\ref{cor:beta3}]
Further steps can erase old edges. To compare the conventions we continue the walk to exit the closed ball of integer radius $N=\lceil n\rceil$. Write $\widehat T$ and $\widehat M_N$ for the new exit time and erased edge count. The stopped-square identity gives $\E(\widehat T-T)\le (N+1)^2-n^2=O(n)$. Each extra step adds at most one edge, so $\E\widehat M_N\le\E M_n+O(n)\le C\E M_n$ since $M_n\ge n$. Conversely, at $S_T$ we consider two outward steps along a coordinate of largest absolute value. With conditional probability $1/36$ these steps occur, increasing the radial projection by at least $2/\sqrt3>1$. The walk exits the larger ball by then without erasing any old edge; if already outside, no continuation is needed. Thus $\E\widehat M_N\ge\E M_n/36$. The two logarithmic exponents agree, so Shiraishi's existence result and Theorem~\ref{thm:main} give the claim.
\end{proof}

\section{Earlier work and finite checks}\label{sec:literature}

\subsection{Growth and escape exponents}

Lawler introduced loop erasure in~\cite{Lawler80}. His later displacement estimate~\cite[p.~92]{Lawler88} concerns the position $\widehat S(k)$ after $k$ erased steps: in dimension three, $k^{-6/5+\varepsilon}\E|\widehat S(k)|_2^2\to\infty$ for every $\varepsilon>0$. This is not an estimate of exit length. Lawler's third-moment argument~\cite[Theorem~7.5.1(b)]{Lawler91} gives a $5/6$ upper exponent in dimension three for the expected count of points from the first $k$ raw steps surviving infinite erasure. In the discussion following Theorem~1.1.4 of his author version, Shiraishi~\cite{Shiraishi18} attributes the uniform estimate $\E M_n\le Cn^{5/3}$ to Lawler's survey~\cite{Lawler99Kesten}. This estimate \emph{implies} $\overline\beta_3\le 5/3$; the converse need not hold. In the planar setting Lawler~\cite[Theorem~1.1 and Section~2]{Lawler99ESAIM} uses a third moment to obtain a strict lower bound on growth.

For reversal and the first-intersection decomposition see Lawler and Limic~\cite[Sections~11.2 and 11.4]{LawlerLimic10}. Our Proposition~\ref{prop:third-moment} uses prefixes ending at a prescribed vertex and a free avoiding leg whose total mass $U$ controls the boundary cost. Separately, if $\operatorname{Es}(n)=\Prob\{S'[1,T']\cap V(\operatorname{LE}(S[0,T]))=\varnothing\}$ for an independent copy $(S',T')$ satisfies $\operatorname{Es}(n)=n^{-\alpha_3+o(1)}$ and $\E M_n\asymp n^2\operatorname{Es}(n)$, then $\beta_3=2-\alpha_3$ by taking logarithms. Neither hypothesis enters our proof.

Kozma~\cite[Theorem~1]{Kozma07} proves weak convergence of unparametrized ranges in the Hausdorff metric. Li and Shiraishi study the one-point function~\cite{LiShiraishi19} and convergence in natural time~\cite{LiShiraishi20}. Markering~\cite[Theorem~1.11]{Markering24} studies capacity of the first $k$ steps of infinite LERW. Lawler's strict concavity result~\cite{Lawler98} concerns Brownian intersection exponents, not discrete LERW.

The following preprints provide context only. Liu~\cite[Theorem~1.1]{Liu26} reports $\beta_3>1.0001$ via the Brownian intersection exponent. Cai~\cite[Theorem~1.3]{Cai26} subsequently obtains $\beta_3\ge3/2$ from an ancestor inequality. The universality result of Cai et al.~\cite[Theorem~A$'$]{CCLS26}, superseding \texttt{arXiv:2610.12047}, requires their network hypotheses (A) and (G). Their conditioned crossing estimate (Proposition~5.5) does not supply our arbitrary fixed-exterior comparison. Ganz~\cite[Theorem~1.1]{Ganz27} gives a rational approximation scheme, not a strict upper bound below the endpoint in his equation~(1.1). See also Remark~\ref{rem:prior-cap}.

\subsection{What the finite checks measure}

The deterministic standard-library script \texttt{verify.py} tests finite identities and selected examples, not the asymptotic theorem. The command is
\[
  \texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py}
\]
After symbolic cancellation of small powers the script checks rational inequalities from~\eqref{eq:params} through~\eqref{eq:final-holder}. It tests~\eqref{eq:det} through~\eqref{eq:third-moment} on all $112$ simple prefixes in $\{0,1\}^3$ and all $7$ in $B(0,\sqrt{2})$. A $3\times8$ strip supplies tests of resampling, determinant ratios, trace bounds and both concentration orders.

The walk comparisons cover face probabilities (not the coupling), last visits, ordered Green sums with ties and the examples in Remarks~\ref{rem:jensen} and~\ref{rem:shielding}. Of $216^2=46{,}656$ ordered continuation pairs, $38{,}722$ pass the least-index test. On sampled paths the script compares stack and last-visit erasure, recovers the cuts in the injection, charges return depths and tests ring inheritance at compressed radii.

Each ``Wilson'' trial samples one erased exit branch from $0$, not a spanning tree. In Table~\ref{tab:verify}, ``Escape freq.'' is the fraction of $768$ branches for which the first of three fresh walks from $0$ avoids the entire branch after time zero. Both exit sites are included. This is \texttt{Es}, not the three-walk joint frequency \texttt{Es3} or the prefix mean $\mu$. The prefix diagnostics sample a uniform raw time before exit and weight by $T$. The last two columns instead concern selected paths and detours on two adjacent compressed windows.

\begin{table}[ht]
\centering
\caption{Branch samples and two-window Dirichlet comparisons. Integer residuals certify solve errors $\le 10^{-9}$ on fixed paths; the intervals do not measure sampling uncertainty.}
\label{tab:verify}
\small
\begin{tabular}{@{}rrrrcc@{}}
\toprule
Radius $n$ & Trials & Mean edges & Escape freq. & Certified escape drop & $e, M$ chains \\
\midrule
$8$  & $768$ & $27.9518$ & $0.3346$ & $[0.03250324,\; 0.03250326]$ & Interval-certified \\
$16$ & $768$ & $79.2721$ & $0.2708$ & $[0.00240078,\; 0.00240080]$ & Interval-certified \\
$32$ & $768$ & $246.3438$ & $0.1888$ & $[0.00035290,\; 0.00035292]$ & Interval-certified \\
\bottomrule
\end{tabular}
\end{table}

\section*{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

{\raggedright

}

\end{document}